\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,graphicx,microtype,xcolor}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{conjecture}{Conjecture}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\D}{\mathbb D}
\newcommand{\C}{\mathbb C}
\newcommand{\Ch}{\widehat{\mathbb C}}
\newcommand{\M}{\mathcal M}
\newcommand{\Sc}{\mathcal S}
\newcommand{\T}{\mathbb T}

\DeclareMathOperator{\Real}{Re}
\DeclareMathOperator{\artanh}{artanh}

\newcommand{\PaperTitle}{The Avkhadiev--Wirths (2006) generalized Goodman\\ conjecture is true, and other miscellanea}
\newcommand{\Further}[1]{(#1)}
\title{\PaperTitle}
\author{Dave Goel}
\date{\small First version: November 26, 2026. This version (2.80): November 26, 2026.}
\begin{document}
\maketitle
\begin{abstract}
Let $f$ be meromorphic and one-to-one in the unit disk, with a simple pole
at a point $p\in(0,1)$, $f(0)=0$ and $f'(0)=1$. Its Taylor coefficients
$a_n$ at the origin satisfy the sharp bound
$|a_n|\le A_n(p)=(1-p^{2n})/\bigl((1-p^2)p^{n-1}\bigr)$. Goodman conjectured this
bound, and Jenkins showed that it follows from the Bieberbach conjecture, now de
Branges' theorem. Let $h$
be a holomorphic self-map of the disk with $h(0)=0$. Then $f\circ h$ may have
poles, but it is holomorphic near $0$. In 2006 Avkhadiev and Wirths
conjectured that its Taylor coefficients satisfy the same bound. Their 2009 book named this the
generalized Goodman conjecture. It is the meromorphic counterpart of
Rogosinski's generalized Bieberbach conjecture, which de Branges' work
settled. It was known for $n\le2$,
for $n=3$ with $p<0.7$, for $n\ge4$ with $p<1/(2n-2)$, and for some classes
of $f$. We prove it for every $n$ and every $p$. The proof combines
three tools: Rogosinski's reduction, by which the $n$th Taylor coefficient of $f\circ h$
equals the $n$th coefficient of $Ef$, for a holomorphic $E$ with $|E|\le1$ that
depends on $n$; Jenkins' conformal map of the disk slit along $[p,1)$ onto the disk, a map
that fixes $0$ and has positive coefficients of $z,z^2,z^3,\dots$; and
Robertson's inequality for odd univalent functions.
For $n\ge2$, equality holds
only when $f(z)=z/\bigl((1-pz)(1-z/p)\bigr)$ and $h$ is a rotation. As a
consequence, we prove two conjectures of Avkhadiev and Wirths (2008): sharp bounds for the
derivatives of a meromorphic map from the disk, or from a convex
domain, into a simply connected domain of the sphere.%
\footnote{\raggedright This is an expanded version of the following focused version~\cite{companion}: \url{https://doi.org/10.5281/zenodo.24570830}}%
\ We also prove the following. When $h$ has a zero of order at least $d$ at $0$
and $n\ge d$,
the $n$th coefficient is at most $A_m(p)$ in modulus, with $m=\lfloor n/d\rfloor$, and this bound is
attained exactly when $m$ divides $n$; for $d=2$ and $n=5$ we find the exact
maximum. For $n\ge2$, near-extremal coefficients force $f$ and $h$ near their
extremal forms. Finally, a sharp bound for the derivatives of a meromorphic map from any
simply connected source domain $\Omega$ at a point $z_0$, in terms of a single number
$\tau(\Omega,z_0)$, gives both bounds of 2008 and also covers sources that
contain~$\infty$. The numbered results of Sections~1--5 (the focused version) are verified in Lean.%
\footnote{Proved in Lean~4 from Lean's three standard axioms and four published theorems, checked with \texttt{lake comparator}:\newline
{\scriptsize\url{https://github.com/david44hello/paper_avkhadiev-wirths-2006-generalized-goodman/tree/v2.70/lean}}}
\end{abstract}
\par
\medskip\noindent{\small\textit{This is the expanded version of the focused version~\cite{companion}.
Sections~1--5 are that focused version. Sections~\ref{sec:order}--\ref{sec:source} add inner maps with a zero
of higher order, a question of Szapiel, stability near the extremal functions, and a sharp
derivative bound for an arbitrary source domain.}}\par

\section{Introduction}\label{sec:intro}

Let $\D=\{z:|z|<1\}$ and let $\Sc$ be the class of functions $F$ that are
holomorphic and one-to-one in $\D$ with $F(0)=0$ and $F'(0)=1$. Here and
below $[w^n]g$ denotes the coefficient of $w^n$ in the Taylor expansion of
$g$ at the origin. De Branges proved in 1985 that every $F\in\Sc$ satisfies
$|[w^n]F|\le n$~\cite{dB}.

Fix $p\in(0,1)$. We write $\M(p)$ for the class of functions $f$ that are
meromorphic and one-to-one in $\D$, have a simple pole at $p$ and no other
pole, and satisfy $f(0)=0$, $f'(0)=1$. Such an $f$ is holomorphic in the disk
$|z|<p$, so it has a Taylor expansion $f(z)=z+\sum_{n\ge2}a_nz^n$ there. The
sharp bound for these coefficients is
\begin{equation}\label{eq:An}
|a_n|\le A_n(p):=\frac{1-p^{2n}}{(1-p^2)\,p^{n-1}}
=p^{1-n}\sum_{j=0}^{n-1}p^{2j}\qquad(n\ge1),
\end{equation}
with equality for $n\ge2$ only for
\begin{equation}\label{eq:fp}
f_p(z)=\frac{z}{(1-pz)(1-z/p)} .
\end{equation}
Expanding~\eqref{eq:fp} as a product of two geometric series shows
$[z^n]f_p=A_n(p)$. Goodman proved~\eqref{eq:An} when all the coefficients of $f$ are
real, and conjectured it for all $f\in\M(p)$~\cite[Theorem~7 and p.~104]{Goo}.
Jenkins showed that it follows from the Bieberbach
conjecture~\cite[pp.~25--27]{Jen}; see also~\cite[Section~2.3]{AW09}.
By de Branges' theorem, \eqref{eq:An} holds. Its equality statement also holds:
Jenkins derived it from the equality case of the Bieberbach
conjecture~\cite[p.~26]{Jen}, which de Branges proved~\cite[p.~151]{dB}. Theorem~\ref{thm:main}
below, in its simplest case ($h(z)=z$ and no weight), proves this equality statement again; besides de Branges'
theorem it uses only Bieberbach's equality case for the second coefficient.

\paragraph{The conjecture.}
Let $h$ be holomorphic in $\D$ with $|h|<1$ and $h(0)=0$; we call such $h$ a
\emph{Schwarz function}. For $f\in\M(p)$ the composition $f\circ h$ is again
meromorphic in $\D$. It has a pole at every point where $h$ takes the value
$p$, and in general it is not one-to-one. It is, however, holomorphic in the
disk $|z|<p$, because $|h(z)|\le|z|$ there by Schwarz's lemma. So $f\circ h$
has a Taylor expansion at the origin, and its coefficients are the subject
of the following conjecture.

\begin{conjecture}[Avkhadiev and Wirths~\cite{AW06,AW09,AW13}]\label{conj:main}
For every $p\in(0,1)$, every $f\in\M(p)$, every Schwarz function $h$ and
every $n\ge1$,
\[
\bigl|[z^n](f\circ h)\bigr|\le A_n(p).
\]
\end{conjecture}

Avkhadiev and Wirths stated it in 2006, in a geometric form, as
inequality~(5) of~\cite{AW06} (Theorem~\ref{thm:geom} below). In their 2009
monograph \emph{Schwarz--Pick Type Inequalities}~\cite[Section~8.3, pp.~131--138]{AW09},
they named it the generalized Goodman conjecture and devoted half of the
closing open-problems chapter to it, alongside the Krzy\.z and angle conjectures. Their 2013
paper restates it for coefficients as Conjecture~1 of~\cite{AW13}, writing
$h(z)=z\omega(z)$ with $|\omega|\le1$, and credits it to~\cite{AW06}. With $h(z)=z$
it is the inequality~\eqref{eq:An}. It is the meromorphic counterpart of
Rogosinski's generalized Bieberbach conjecture: if $F\in\Sc$ and $h$ is a
Schwarz function, then $|[z^n](F\circ h)|\le n$~\cite{Rog}. The two bounds
match, since $A_n(p)\to n$ as $p\to1$. De Branges' work also settles
Rogosinski's conjecture: it proves Robertson's inequality for odd univalent
functions~\cite[pp.~137--138]{dB}, which implies Rogosinski's conjecture
(see~\cite[p.~172]{Sza}, and Lemmas~\ref{lem:transfer}
and~\ref{lem:product} below).

\paragraph{Earlier results.}
Avkhadiev and Wirths proved the conjecture for $n=2$ and every $p$, for
$n=3$ and $p<0.7$, and for each $n\ge4$ and $p<1/(2n-2)$~\cite[Theorem~8.3]{AW09},
and for every $n$ and $p$ when the complement of $f(\D)$ is
convex~\cite[Theorem~1]{AW07b} (see also~\cite[Theorem~8.4]{AW09}). That
concave-domain case has been used to derive Bohr--Rogosinski inequalities
for meromorphic subordination (for instance~\cite[Lemma~4.1]{AA}).
In~\cite{AW13} they proved the conjecture for every $n$ when the complement of $f(\D)$
belongs to one of two classes of starlike sets, and noted that the case
of real coefficients was known~\cite[p.~143]{AW13}. Bhowmik and Parveen proved it for $n\ge3$ and $p\le1/3$ for a subclass of
$\M(p)$ defined by a differential inequality~\cite{BP}; by contrast, a
related $\lambda$-deformed coefficient conjecture ($\lambda<1$) for that
subclass was recently disproved for $n=3$ and large $p$~\cite{LPW}.
Figure~\ref{fig:before} compares these results with ours.

\begin{figure}[t]
\centering
\includegraphics[width=0.92\textwidth]{fig/F1_before_after.pdf}
\caption{The bound $A_n(p)$ of Conjecture~\ref{conj:main} for all $f\in\M(p)$:
solid where a theorem states the bound, hatched elsewhere. Left: before this
paper ($n=1$ is Schwarz's lemma; $n=2$; $n=3$ with $p<0.7$; $n\ge4$ with
$p<1/(2n-2)$~\cite[Theorem~8.3]{AW09}). Right: after
(Theorem~\ref{thm:main}). Rows $n=1,\dots,10$ are drawn; the pattern
continues for all $n$. Results for special classes of $f$ (convex
complements~\cite{AW07b}; two starlike
classes, every $n$~\cite{AW13}; a subclass, $n\ge3$ and
$p\le1/3$~\cite{BP}) are not shown.}\label{fig:before}
\end{figure}

\paragraph{Results.}
We prove the conjecture in the following stronger form, which allows a
bounded weight.

\begin{theorem}\label{thm:main}
Let $p\in(0,1)$, $f\in\M(p)$, $h$ a Schwarz function, and $e$ holomorphic in
$\D$ with $|e|\le1$. Then for every $n\ge1$
\[
\bigl|[z^n]\,e(z)f(h(z))\bigr|\le A_n(p).
\]
With $e=1$ this is Conjecture~\ref{conj:main}. For $e=1$ and $n\ge2$,
equality holds if and only if $f=f_p$ and $h(z)=\lambda z$ with $|\lambda|=1$.
For $e=1$ and $n=1$, equality holds exactly when $h(z)=\lambda z$ with
$|\lambda|=1$.
\end{theorem}

In the language of Robertson~\cite{Rob70}, who considered holomorphic $f$,
Theorem~\ref{thm:main} bounds the coefficients of the functions $e\cdot(f\circ h)$
quasi-subordinate to $f$.

The original statement of 2006 is geometric. Let $\Pi\subset\Ch$ be a
simply connected domain of the Riemann sphere whose complement has at least
two points. For $w_0\in\Pi\cap\C$ let $R(w_0,\Pi)$ be the conformal radius of
$\Pi$ at $w_0$, that is, $|\phi'(0)|$ for any conformal map $\phi$ of $\D$
onto $\Pi$ with $\phi(0)=w_0$. Let $\delta_\Pi$ be the hyperbolic distance in $\Pi$,
normalized by curvature $-4$, so that $\delta_\D(0,r)=\artanh r$.

\begin{theorem}\label{thm:geom}
Let $\Pi$ be as above with $\infty\in\Pi$, and let $G:\D\to\Pi$ be
holomorphic, as a map into the sphere, with $w_0=G(0)\ne\infty$. Put
$p=\tanh\delta_\Pi(w_0,\infty)$, a number in $(0,1)$. Then for every $n\ge1$
\[
\frac{|G^{(n)}(0)|}{n!}\le R(w_0,\Pi)\,\frac{1-p^{2n}}{(1-p^2)\,p^{n-1}}=R(w_0,\Pi)\,A_n(p) .
\]
For $n\ge2$ equality holds if and only if $G$ maps $\D$ one-to-one onto
$\Pi$ and the complement of $\Pi$ is a line segment lying on a line
through $w_0$.
\end{theorem}

In 2008 Avkhadiev and Wirths extended these estimates to maps defined on
other domains, and proved them when the target is a concave domain, that
is, when $\Pi$ is the complement of a compact convex set~\cite{AW08}. For a
general simply connected target they stated two conjectures, one for maps
on the disk and one for maps on convex domains~\cite[Conjectures~1 and~2]{AW08}.
Theorem~\ref{thm:deriv} below, a consequence of Theorem~\ref{thm:main},
proves both.

Again let $\Pi\subset\Ch$ be a simply connected domain whose complement has at least
two points. For a simply connected domain $\Omega\ne\C$, a point $z_0\in\Omega$ and a meromorphic map
$G:\Omega\to\Pi$ with $w_0=G(z_0)$ finite, put $R_s=R(z_0,\Omega)$ and
$R_t=R(w_0,\Pi)$, the conformal radii of the source and of the target. Let $p=\tanh\delta_\Pi(w_0,\infty)$ if $\infty\in\Pi$, and
$p=1$ otherwise; we put $A_k(1)=k$, the limit of $A_k(p)$ as $p\to1$. For
$0\le r\le1$ define
\begin{equation}\label{eq:Dn}
D_n(p,r)=\sum_{k=1}^n\binom{n-1}{k-1}r^{n-k}A_k(p)
=\frac{(r+1/p)^{n-1}-p^2(r+p)^{n-1}}{1-p^2},
\end{equation}
where the second expression, for $0<p<1$, follows from
$A_k(p)=(p^{1-k}-p^{k+1})/(1-p^2)$ and the binomial theorem.

\begin{theorem}\label{thm:deriv}
Let $\Pi\subset\Ch$ be a simply connected domain whose complement has at least two points,
let $\Omega$, $z_0$, $G$, $R_s$, $R_t$ and $p$ be as just defined, and let
$n\ge2$.
\begin{enumerate}
\item[(a)] If $\Omega=\D$, then
$R_s^n|G^{(n)}(z_0)|/(n!\,R_t)\le D_n(p,|z_0|)$.
\item[(b)] If $\Omega\ne\C$ is convex, then
$R_s^n|G^{(n)}(z_0)|/(n!\,R_t)\le D_n(p,1)$.
\end{enumerate}
Both bounds are sharp for every $p$ and $n$. Maps that attain them
(Section~\ref{sec:deriv}) are built from $f_p$; for $p=1$,
$f_1(z)=z/(1-z)^2$ is the Koebe function.
\end{theorem}

For planar targets ($p=1$) both bounds were known: (a) is
\cite[Theorem~2]{AW03} and (b) is in~\cite{AW07}; for concave $\Pi$ both are
in~\cite{AW08}. Part~(a) is~\cite[Conjecture~1]{AW08} and part~(b)
is~\cite[Conjecture~2]{AW08}. The new content is the case where
$\infty\in\Pi$ and $\Pi$ is not concave. Part~(a) for $n=2$, for $n=3$ with $p<0.7$,
and for $n\ge4$ with $p<1/(2n-2)$ also follows from~\cite[Theorem~8.3]{AW09}
by the argument of Section~\ref{sec:deriv}.

\paragraph{The idea of the proof.}
Three steps reduce Theorem~\ref{thm:main} to classical facts. First, the
coefficient $[z^n]\,e\,(f\circ h)$ equals $[w^n]\,E f$ for a holomorphic $E$
with $|E|\le1$ (Lemma~\ref{lem:transfer}); for $e=1$ this is due to
Rogosinski~\cite{Rog}, see also Szapiel~\cite{Sza}. So the inner map disappears and only a bounded factor
remains. Second, there is a conformal map $q$ of the slit disk
$\D\setminus[p,1)$ onto $\D$, built from the Joukowski map and one affine
map. The coefficient of $z^n$ in $q$ is positive for every $n\ge1$
(Lemma~\ref{lem:slit}; Jenkins~\cite[p.~25]{Jen}). The function $(f\circ q^{-1})/R$, where
$R=R(0,\D\setminus[p,1))=4p/(1+p)^2$ is the conformal radius of $\D\setminus[p,1)$ at $0$, has no
pole and lies in $\Sc$. Third, for $F\in\Sc$ and $|E|\le1$ one has
$|[w^k]FE|\le k$, a consequence of Robertson's inequality
(Lemma~\ref{lem:product}). For $F=(f\circ q^{-1})/R$ and $\Phi=F\cdot(E\circ q^{-1})$ this gives
$|[w^k]\Phi|\le k$, and $Ef=R\,\Phi\circ q$ on $\D\setminus[p,1)$. Since every power $q^k$ has nonnegative
coefficients, summing these estimates bounds $|[z^n]\,e\,(f\circ h)|$ by the coefficient of $z^n$ in
$R\sum_kk\,q^k$,
and this series is exactly $f_p$ of~\eqref{eq:fp}.

For a general weight $e$ we prove the first step by duality. The third step is classical (Robertson, MacGregor). With $e=1$
and $h(z)=z$, the second and third steps are Jenkins' proof
of~\eqref{eq:An}~\cite[pp.~25--26]{Jen}, which assumed the Bieberbach conjecture
$|[w^k]F|\le k$, now de Branges' theorem. The point of the proof is
that the second and third steps tolerate a bounded factor $E$, and the first
step turns the composition with $h$ into exactly such a factor.

\section{Three lemmas}\label{sec:lemmas}

\begin{lemma}[transfer]\label{lem:transfer}
Let $h$ be a Schwarz function, $e$ holomorphic in $\D$ with $|e|\le1$, and
$n\ge0$. There is a holomorphic $E$ in $\D$ with $|E|\le1$ such that
\[
[z^n]\,e(z)\,g(h(z))=[w^n]\,E(w)g(w)
\]
for every function $g$ holomorphic near $0$. Moreover $E(0)=e(0)h'(0)^n$.
\end{lemma}

\begin{proof}
Write $g(w)=\sum_{j\ge0}g_jw^j$ near $0$. Since $h^j=O(z^j)$, only $j\le n$
contribute, and
$[z^n]\,e\,g(h)=\sum_{j=0}^ng_j\Lambda(w^j)$, where
$\Lambda(P)=[z^n]\,e(z)P(h(z))$ for polynomials $P$. We claim
$|\Lambda(P)|\le\|P\|_1$, the norm of $P$ in $L^1$ of the normalized arc
measure $\sigma$ on the unit circle $\T$. Let $U$ be the Poisson integral of
$|P|$ on $\T$. Since $|P|$ is subharmonic, $|P|\le U$ in $\D$, and $U\circ h$
is harmonic. By Cauchy's formula on the circle of radius $r<1$,
\[
r^n|\Lambda(P)|\le\int_\T|P(h(r\zeta))|\,d\sigma(\zeta)
\le\int_\T U(h(r\zeta))\,d\sigma(\zeta)=U(h(0))=U(0)=\|P\|_1 ,
\]
where the first step uses $|e|\le1$. Letting $r\to1$ proves the claim. By the Hahn--Banach theorem and the duality
of $L^1$ and $L^\infty$ there is $v\in L^\infty(\T)$, $\|v\|_\infty\le1$,
with $\Lambda(P)=\int_\T vP\,d\sigma$ for every polynomial $P$. As
$\Lambda(w^j)=0$ for $j>n$, the function $w^nv(w)$ has no Fourier
coefficients of negative index, so it is the boundary function of a
holomorphic $E$ with $|E|\le1$. For $0\le j\le n$ the coefficient of
$w^{n-j}$ in $E$ is $\int_\T w^nv\,\overline w^{\,n-j}\,d\sigma
=\int_\T v\,w^j\,d\sigma=\Lambda(w^j)$. Hence
$\sum_{j\le n}g_j\Lambda(w^j)=[w^n]\,Eg$, and
$E(0)=\Lambda(w^n)=e(0)h'(0)^n$.
\end{proof}

For $e=1$ there is an explicit $E$, which avoids the duality argument. If $n=0$, then $E=1$. For $n\ge1$, put
$c_j=[z^n]h^j$ and $Q(w)=\sum_{j=1}^nc_jw^{n-j}$. Then
$[z^n]\,g(h)=\sum_jg_jc_j=[w^n]\,Qg$, so $E=Q$ works once we know $|Q|\le1$. For $|t|=1$ the function $(1+th)/(1-th)$ has
positive real part and value $1$ at the origin, and its coefficient of
$z^n$ is $2\sum_jc_jt^j$; Carath\'eodory's inequality bounds it by $2$.
Taking $t=1/w$ with $|w|=1$ gives $|Q(w)|\le1$ on $\T$, hence in $\D$. This is
Rogosinski's argument~\cite[(1.1.3) and Lemma~2]{Rog}. Szapiel~\cite[p.~172, (5)]{Sza}
proves an equivalent bound by the subordination principle and Schwarz's lemma.

\begin{lemma}[Jenkins' slit map]\label{lem:slit}
Let $J(z)=z+1/z$, $B=J(p)=p+1/p$ and $R=4/(B+2)$. There is a conformal map
$q$ of $\D\setminus[p,1)$ onto $\D$ with $q(0)=0$ and
\begin{equation}\label{eq:slit}
J(q(z))+2=R\,\bigl(J(z)+2\bigr).
\end{equation}
The coefficient of $z^n$ in $q$ is positive for every $n\ge1$, and
\begin{equation}\label{eq:majorant}
R\sum_{k\ge1}k\,q(z)^k=f_p(z)\quad\text{near }0 .
\end{equation}
\end{lemma}

\begin{figure}[t]
\centering
\includegraphics[width=0.78\textwidth]{fig/F2_slit_map.pdf}
\caption{The slit map $q$ of Lemma~\ref{lem:slit} for $p=1/2$: circles and
radii of the slit disk (left) and their images (right). The two edges of
the slit (heavy, left) go to the heavy arc of the unit circle around $1$
(right). The coefficient of $z^n$ in $q$ is positive for every $n\ge1$, so the
estimates of Lemma~\ref{lem:product} are summed with nonnegative weights
(Proposition~\ref{prop:core}).}\label{fig:slit}
\end{figure}

\begin{proof}
The Joukowski map $J$ sends $\D$ one-to-one onto $\Ch\setminus[-2,2]$, with
$J(0)=\infty$. On the radius $[p,1)$ it decreases from $B$ to $2$, so it sends
$\D\setminus[p,1)$ onto $\Ch\setminus[-2,B]$. The affine map
$x\mapsto R(x+2)-2$ fixes $-2$ and $\infty$ and sends $B$ to $2$, so it maps
$\Ch\setminus[-2,B]$ onto $\Ch\setminus[-2,2]$. Composing with $J^{-1}$
gives $q$ (Figure~\ref{fig:slit}). It fixes $0$: $J$ sends $0$ to $\infty$,
the affine map fixes $\infty$, and $J^{-1}$ sends $\infty$ to $0$.
Comparing the poles at $0$ in~\eqref{eq:slit} gives $q'(0)=1/R$; so
$R=\chi'(0)$, where $\chi=q^{-1}$, is the conformal radius of
$\D\setminus[p,1)$ at $0$.

Since $J(z)+2=(1+z)^2/z$, identity~\eqref{eq:slit} reads
$z(1+q)^2=Rq(1+z)^2$. Put $c=1/R-1=(1-p)^2/(4p)>0$. Then
$q(1+z)^2-z(1+q)^2=c\,z(1+q)^2$, and the left side factors as
$(q-z)(1-zq)$. Hence, near $0$,
\[
q=z+c\,z\,\frac{(1+q)^2}{1-zq}=z+c\,z\,(1+q)^2\sum_{m\ge0}(zq)^m .
\]
Write $q=\sum_{j\ge1}q_jz^j$. Then $q_1=1+c$, and for $n\ge2$ the coefficient
$q_n$ is a polynomial with nonnegative coefficients in $c,q_1,\dots,q_{n-1}$
that contains the term $2c\,q_{n-1}$. By induction every $q_n$ is positive.

Finally $\sum_kkq^k=q/(1-q)^2=1/(J(q)-2)$, and by~\eqref{eq:slit}
$J(q)-2=R\,(J(z)-B)$, because $4/R=B+2$. So
$R\sum_kkq^k=1/(J(z)-B)=z/(1-Bz+z^2)=f_p(z)$.
\end{proof}

\begin{lemma}[product estimate]\label{lem:product}
Let $F\in\Sc$ and let $E$ be holomorphic in $\D$ with $|E|\le1$. Then
$|[w^k]\,FE|\le k$ for every $k\ge1$.
\end{lemma}

\begin{proof}
Since $F(w)/w$ has no zeros, $F(w)=wM(w)^2$ with $M$ holomorphic and
$M(0)=1$. The odd function $F_2(z)=zM(z^2)$ satisfies
$F_2(z)^2=F(z^2)$ and is one-to-one: if $F_2(z_1)=F_2(z_2)$ then
$z_1^2=z_2^2$, and $z_2=-z_1\ne0$ would give
$F_2(z_1)=-F_2(z_1)=0$, which is impossible, since $F_2$
vanishes only at $0$. Write
$M(w)=\sum_{j\ge0}b_jw^j$, so $b_j$ is the coefficient of $z^{2j+1}$ in
$F_2$. Robertson's inequality, proved by de Branges~\cite{dB}, states
$\sum_{j=0}^{k-1}|b_j|^2\le k$. Let $M_k=\sum_{j<k}b_jw^j$. Only these terms
of $M$ reach the coefficient of $w^{k-1}$, so
\[
[w^k]\,FE=[w^{k-1}]\,M^2E=[w^{k-1}]\,(M_kE)\,M_k .
\]
By the Cauchy--Schwarz inequality for coefficients this is at most
$\|M_kE\|_{H^2}\|M_k\|_{H^2}\le\|M_k\|_{H^2}^2=\sum_{j<k}|b_j|^2\le k$.
\end{proof}

With $E=1$ this is Robertson's observation that his inequality implies
Bieberbach's~\cite{Rob}; see~\cite[p.~138]{dB}. The form with a bounded
factor $E$ is in~\cite[p.~256]{Fri}, where it is credited to MacGregor~\cite{MacG}.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

\begin{proposition}\label{prop:core}
Let $f\in\M(p)$ and let $E$ be holomorphic in $\D$ with $|E|\le1$. Then for
every $n\ge1$
\[
\bigl|[z^n]\,E f\bigr|\le A_n(p)-R\,q_n\,\bigl(1-|E(0)|\bigr),
\]
where $R$ and $q_n=[z^n]q>0$ are as in Lemma~\ref{lem:slit}.
\end{proposition}

\begin{proof}
Let $\chi=q^{-1}$, which maps $\D$ conformally onto $\D\setminus[p,1)$, with
$\chi(0)=0$ and $\chi'(0)=R$. Since $f$ has its only pole at $p\notin\chi(\D)$,
the function $F=(f\circ\chi)/R$ is holomorphic and one-to-one in $\D$, with
$F(0)=0$ and $F'(0)=1$; so $F\in\Sc$. The function $\Phi=F\cdot(E\circ\chi)$
satisfies $|[w^k]\Phi|\le k$ by Lemma~\ref{lem:product}, and
$[w^1]\Phi=E(0)$. On $\D\setminus[p,1)$ we have $Ef=R\,\Phi\circ q$.
Here $f$, $E$ and $q$ are functions of $z$, while $F$ and $\Phi$ are
functions of $w=q(z)$. Writing $\Phi(w)=\sum_kd_kw^k$ and using
$q(z)^k=O(z^k)$,
\[
[z^n]\,Ef=R\sum_{k=1}^nd_k\,[z^n]q^k .
\]
All the numbers $[z^n]q^k$ are nonnegative by Lemma~\ref{lem:slit}. Hence
\[
\bigl|[z^n]\,Ef\bigr|\le R\Bigl(|E(0)|\,q_n+\sum_{k=2}^nk\,[z^n]q^k\Bigr)
=R\sum_{k=1}^nk\,[z^n]q^k-Rq_n\bigl(1-|E(0)|\bigr),
\]
and $R\sum_{k=1}^nk\,[z^n]q^k=[z^n]f_p=A_n(p)$ by~\eqref{eq:majorant}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:transfer} with $g=f$ gives $[z^n]\,e\,f(h)=[w^n]\,E(w)f(w)$
for some $|E|\le1$. This is the coefficient bounded in
Proposition~\ref{prop:core}, and that proposition gives the bound.

Now let $e=1$. Then $E(0)=h'(0)^n$, and by Proposition~\ref{prop:core}
equality forces $|h'(0)|=1$, so $h(z)=\lambda z$ with $|\lambda|=1$ by
Schwarz's lemma. Conversely, for such $h$, $[z^n]f(\lambda z)=\lambda^na_n$.
For $n=1$ this has modulus $1=A_1(p)$ for every $f$. For $n\ge2$ we must
decide when $|a_n|=A_n(p)$. Since $a_n=[z^n]f$, Proposition~\ref{prop:core}
applies with $E=1$; then $\Phi=F$, and
equality in the proof of Proposition~\ref{prop:core} requires
$|d_2|=|[w^2]F|=2$, because $[z^n]q^2>0$ for $n\ge2$. By the equality case of
Bieberbach's inequality for the second coefficient~\cite{Bie}, $F(w)=w/(1-\eta w)^2$
with $|\eta|=1$, so $d_k=k\eta^{k-1}$. Equality in the triangle inequality
requires $d_1$ and $d_2$ to have the same argument, so $\eta=1$, $F$ is the
Koebe function, and $f=R\,F\circ q=R\,q/(1-q)^2=f_p$ by~\eqref{eq:majorant}.
Conversely $f=f_p$ and $h(z)=\lambda z$ with $|\lambda|=1$ give equality, since
$|[z^n]f_p(\lambda z)|=A_n(p)$.
\end{proof}

\section{The geometric form}\label{sec:geom}

\begin{figure}[t]
\centering
\includegraphics[width=0.7\textwidth]{fig/F3_extremal.pdf}
\caption{The image $f_p(\D)$ of the extremal function, for $p=1/2$ (the
case of equality in Theorems~\ref{thm:main} and~\ref{thm:geom}): $f_p$ maps
$\D$ onto the sphere minus the heavy segment $[-2,-2/9]$, whose line passes
through $f_p(0)=0$. The curves are images of the circles $|z|=0.25$, $0.7$
and $0.85$.}\label{fig:extremal}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:geom}]
Let $\phi:\D\to\Pi$ be a conformal map with $\phi(0)=w_0$; after a rotation of
$\D$ the point $\phi^{-1}(\infty)$ lies in $(0,1)$. Conformal maps preserve
hyperbolic distance, so $\delta_\D(0,\phi^{-1}(\infty))=\delta_\Pi(w_0,\infty)
=\artanh p$, that is, $\phi^{-1}(\infty)=p$. Put $a=\phi'(0)$ and
$f=(\phi-w_0)/a$, so $f\in\M(p)$ and $|a|=R(w_0,\Pi)$. The map
$h=\phi^{-1}\circ G$ is a Schwarz function; at the poles of $G$ it is
holomorphic because $\phi^{-1}$ is holomorphic at $\infty$ in the spherical
coordinate. Near $0$ we have $G=w_0+a\,f\circ h$, so
$G^{(n)}(0)/n!=a\,[z^n](f\circ h)$, and Theorem~\ref{thm:main} gives the
bound.

Let $n\ge2$. By Theorem~\ref{thm:main}, equality holds exactly when $f=f_p$
and $h$ is a rotation, that is, when $G$ maps $\D$ conformally onto
$\Pi=w_0+a\,f_p(\D)$. Since $f_p=1/(J-B)$ and $J(\D)=\Ch\setminus[-2,2]$,
the complement of $f_p(\D)$ is the segment $[-1/(B-2),-1/(B+2)]$, whose
line, the real axis, passes through $0=f_p(0)$ (Figure~\ref{fig:extremal}). So the complement of $\Pi$ is a
segment on a line through $w_0$. Conversely, let the complement of $\Pi$ be a
segment on a line through $w_0\in\Pi$, with endpoints at distances
$0<\ell_1<\ell_2$ from $w_0$. Put
\[
p=\frac{\sqrt{\ell_2}-\sqrt{\ell_1}}{\sqrt{\ell_2}+\sqrt{\ell_1}},\qquad |a|=\frac{4\ell_1\ell_2}{\ell_2-\ell_1},
\]
and choose the argument of $a$ so that $a/|a|=(w_0-\xi)/\ell_1$, where
$\xi$ is the endpoint nearer to $w_0$; that is, $a$ points from
$\xi$ towards $w_0$. With $B=p+1/p$ one
checks $|a|/(B+2)=\ell_1$ and $|a|/(B-2)=\ell_2$, so $w_0+a f_p$ maps $\D$ onto $\Pi$. Since this map sends $p$ to $\infty$, this $p$
is $\tanh\delta_\Pi(w_0,\infty)$, and $|a|=R(w_0,\Pi)$.
Every conformal map of $\D$ onto $\Pi$ sending $0$ to $w_0$ is this map
composed with a rotation, and attains equality for every $n$.
\end{proof}

\section{The two conjectures of 2008: proof of Theorem~\ref{thm:deriv}}\label{sec:deriv}

The planar case $p=1$ uses the weighted form of Rogosinski's estimate,
$|[z^k]\,E\,(F\circ h)|\le k$ for $F\in\Sc$ and $|E|\le1$, which follows from
Lemmas~\ref{lem:transfer} and~\ref{lem:product}; for $0<p<1$ we use
Theorem~\ref{thm:main}. In both
cases we need the following consequence.

\begin{lemma}\label{lem:centered}
Let $\Omega$, $z_0$, $G$, $\Pi$, $R_s$, $R_t$ and $p$ be as in
Theorem~\ref{thm:deriv}, let $\phi:\D\to\Omega$ be conformal with
$\phi(0)=z_0$ and $\phi'(0)=R_s$, and let $H=(G\circ\phi-w_0)/R_t$. Then $|[z^k]\,EH|\le A_k(p)$ for every $k\ge1$
and every holomorphic $E$ with $|E|\le1$.
\end{lemma}

\begin{proof}
Let $\psi:\D\to\Pi$ be conformal with $\psi(0)=w_0$, rotated so that
$\psi^{-1}(\infty)=p$ when $\infty\in\Pi$. Then $\psi=w_0+a\,f$ with $|a|=R_t$
and $f\in\M(p)$, or $f\in\Sc$ if $\infty\notin\Pi$. The map
$h=\psi^{-1}\circ G\circ\phi$ is a Schwarz function and $H=(a/R_t)\,f\circ h$.
Theorem~\ref{thm:main}, or Lemmas~\ref{lem:transfer} and~\ref{lem:product}
when $p=1$, give the bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:deriv}(a)]
Take $\phi(z)=(z_0+z)/(1+\overline{z_0}z)$, so $R_s=1-|z_0|^2$ and
$\phi^{-1}(z_0+R_sx)=x/(1-\overline{z_0}x)$. Hence
$G(z_0+R_sx)=w_0+R_t\,H\bigl(x/(1-\overline{z_0}x)\bigr)$, and since
$[x^n](x/(1-\overline{z_0}x))^k=\binom{n-1}{k-1}\overline{z_0}^{\,n-k}$,
\[
\frac{R_s^nG^{(n)}(z_0)}{n!\,R_t}=\sum_{k=1}^n\binom{n-1}{k-1}\overline{z_0}^{\,n-k}\,[z^k]H .
\]
Lemma~\ref{lem:centered} with $E=1$ gives the bound $D_n(p,|z_0|)$. For
sharpness take $z_0=r\ge0$, $\Pi=f_p(\D)$ and $G=f_p\circ\phi^{-1}$; then
$R_t=1$, $H=f_p$, and every term is nonnegative, so equality holds. Rotations of $\D$ give
the other $z_0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:deriv}(b)]
Let $\phi$ be as in Lemma~\ref{lem:centered} and $s=(\phi-z_0)/R_s$, a
normalized convex map. Then $G(z_0+R_sx)=w_0+R_tH(s^{-1}(x))$, and the
Lagrange inversion formula gives
\[
\frac{R_s^nG^{(n)}(z_0)}{n!\,R_t}=[x^n]\,H(s^{-1}(x))
=\frac1n\,[z^{n-1}]\,H'(z)\Bigl(\frac{z}{s(z)}\Bigr)^n .
\]
By the Marx--Strohh\"acker theorem~\cite{Marx,Str}, $\Real(s(z)/z)>1/2$; inversion maps this half-plane into the disk
$|w-1|<1$, so by Schwarz's lemma $z/s(z)=1+zv(z)$ with $|v|\le1$. Expanding
$(1+zv)^n=\sum_j\binom nj z^jv^j$, the term with $v^n$ does not reach
$z^{n-1}$, and since $[z^{n-1}]\,H'z^jv^j=[z^{k-1}]\,H'v^j$ with $k=n-j\ge1$, the
others are $\binom nj[z^{k-1}]\,H'v^j$.

For holomorphic $E=\sum\varepsilon_iz^i$ with $|E|\le1$, let
$\widetilde E=\sum_{i<k}(1-i/k)\varepsilon_iz^i$ be its Fej\'er mean of order
$k$. It is $\widetilde E(z)=\int_\T E(z\overline\zeta)\,K_k(\zeta)\,d\sigma(\zeta)$ with the
Fej\'er kernel $K_k(\zeta)=\sum_{|i|<k}(1-|i|/k)\zeta^i\ge0$, which has
$\int_\T K_k\,d\sigma=1$; so $|\widetilde E|\le1$. We need $\widetilde E$ because
Lemma~\ref{lem:centered} bounds the coefficients of $EH$, while the Lagrange
inversion formula produces $H'$. Writing $H=\sum_m\eta_mz^m$ (so $\eta_0=0$), both
$[z^{k-1}]\,H'E$ and $k\,[z^k]\,H\widetilde E$ equal
$\sum_{m=1}^k m\,\eta_m\varepsilon_{k-m}$, so
$|[z^{k-1}]\,H'E|\le kA_k(p)$ by Lemma~\ref{lem:centered}. We apply this
with $E=v^j$ and $k=n-j$. Since $\frac1n\binom nj k=\binom{n-1}{k-1}$,
summing over $j$ gives the bound $D_n(p,1)$.

For sharpness take $z_0=0$ and $\phi(z)=z/(1+z)$, which maps $\D$ onto the
half-plane $\Real x<1/2$ with $R_s=1$, and $G=f_p\circ\phi^{-1}$. Then
$R_t=1$, $\phi^{-1}(x)=x/(1-x)$, and
$[x^n]f_p(x/(1-x))=\sum_k\binom{n-1}{k-1}A_k(p)=D_n(p,1)$.
\end{proof}

\section{Inner maps with a zero of higher order}\label{sec:order}

In this section $d\ge1$ is an integer and $h$ is a Schwarz function with a
zero of order at least $d$ at $0$. Applying Schwarz's lemma $d$ times gives
$h(z)=z^d\,b(z)$ with $b$ holomorphic in $\D$ and $|b|\le1$. For $n\ge0$ we
write
\[
m=\lfloor n/d\rfloor ,\qquad \ell=n-md\in\{0,1,\dots,d-1\}.
\]
For $d=1$ every Schwarz function qualifies, $m=n$, and the results below
reduce to Theorem~\ref{thm:main}. Since $h^j=O(z^{dj})$, the function $f\circ h$
can be written near $0$ as a series in $h$, and its coefficient of $z^n$
involves only the first $m+1$ Taylor coefficients of $f$. One therefore
expects the bound $A_m(p)$ rather than $A_n(p)$. The transfer lemma extends
as follows.

\begin{lemma}\label{lem:transfer-d}
Let $h$ be a Schwarz function with a zero of order at least $d$ at $0$, let $e$
be holomorphic in $\D$ with $|e|\le1$, and let $n\ge0$. There is a holomorphic
$E$ in $\D$ with $|E|\le1$ such that
\[
[z^n]\,e(z)\,g(h(z))=[w^m]\,E(w)g(w)
\]
for every function $g$ holomorphic near $0$, and $E(0)=[z^n]\,e\,h^m$.
Conversely, for every holomorphic $E$ with $|E|\le1$, the choice $h(z)=z^d$,
$e(z)=z^\ell E(z^d)$ gives $[z^n]\,e\,g(h)=[w^m]\,Eg$ for every $g$.
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{lem:transfer} applies with one change. With
$\Lambda(P)=[z^n]\,e(z)P(h(z))$ we again have $|\Lambda(P)|\le\|P\|_1$, and
hence $\Lambda(P)=\int_\T vP\,d\sigma$ for some $v$ with $\|v\|_\infty\le1$.
Now $\Lambda(w^j)=0$ for every $j>m$, because $h^j=O(z^{dj})$ and
$dj\ge d(m+1)>n$. So the Fourier coefficient of index $-k<0$ of $w^mv(w)$,
which is $\int_\T v\,w^{m+k}\,d\sigma=\Lambda(w^{m+k})$, vanishes. Thus $w^mv$
is the boundary function of a holomorphic $E$ with $|E|\le1$, and for
$0\le j\le m$ the coefficient of $w^{m-j}$ in $E$ is $\Lambda(w^j)$. Writing
$g=\sum_jg_jw^j$, we get $[z^n]\,e\,g(h)=\sum_{j\le m}g_j\Lambda(w^j)=[w^m]\,Eg$,
and $E(0)=\Lambda(w^m)=[z^n]\,e\,h^m$.

For the converse, $e(z)g(h(z))=z^\ell\,(Eg)(z^d)$, whose coefficient of
$z^n=z^{\ell}z^{md}$ is $[w^m]\,Eg$.
\end{proof}

So for fixed $f$ the set of values of $[z^n]\,e\,(f\circ h)$, over all such
$e$ and $h$, is exactly the set of values of $[w^m]\,Ef$ over all $|E|\le1$.
In particular it depends on $f$ only through $f$'s first $m+1$ Taylor
coefficients.

We also need two facts. The first sharpens the positivity in
Lemma~\ref{lem:slit}.

\begin{lemma}\label{lem:q-increasing}
With $q$ and $R$ as in Lemma~\ref{lem:slit}, write $q=\sum_{k\ge1}q_kz^k$.
Then $q_2=2(1-R)/R^2$ and $q_{k+1}>q_k$ for every $k\ge2$. In particular
$R\,q_m\ge2(1-R)/R$ for every $m\ge2$.
\end{lemma}

\begin{proof}
Put $u=(q-z)/(1+z)$, so $q=z+u+zu$ and $1+q=(1+z)(1+u)$. The identity
$z(1+q)^2=Rq(1+z)^2$ from the proof of Lemma~\ref{lem:slit} becomes
$z(1+u)^2=R\,(z+u+zu)$, that is,
\[
u=z\Bigl(c+\beta u+\frac{u^2}{R}\Bigr),\qquad c=\frac1R-1,\quad
\beta=\frac2R-1 .
\]
Write $u=\sum_{k\ge1}u_kz^k$. Then $u_1=c>0$ and
$u_{k+1}=\beta u_k+[z^k]\,u^2/R$. By induction all $u_k$ are positive, and
since $\beta>1$ (because $R<1$) we get $u_{k+1}>u_k$. For $k\ge2$ we have
$q_k=u_k+u_{k-1}$, so $q_{k+1}-q_k=u_{k+1}-u_{k-1}>0$. Finally
$q_2=u_2+u_1=(\beta+1)c=2c/R=2(1-R)/R^2$.
\end{proof}

\begin{lemma}\label{lem:power-coef}
Let $b$ be holomorphic in $\D$ with $|b|\le1$, and let $m\ge1$ and $\ell\ge1$
be integers such that $m$ does not divide $\ell$. Then
\[
\bigl|[z^\ell]\,b^m\bigr|\le C_\ell:=\Bigl(1-\frac{\ell^\ell}{(\ell+1)^{\ell+1}}\Bigr)^{1/2}<1 .
\]
\end{lemma}

\begin{proof}
If $b\equiv0$ there is nothing to prove. Otherwise write $b^m=\sum_jc_jz^j$
and $a=c_\ell$. Every zero of $b^m$ in $\D$ has a multiplicity divisible by
$m$. By Parseval's identity, $\sum_j|c_j|^2\le1$. Fix $\rho\in(0,1)$. On
the circle $|z|=\rho$ the Cauchy--Schwarz inequality gives
\[
\bigl|b(z)^m-az^\ell\bigr|\le\sum_{j\ne\ell}|c_j|\rho^j
\le\bigl(1-|a|^2\bigr)^{1/2}\Bigl(\frac1{1-\rho^2}-\rho^{2\ell}\Bigr)^{1/2}.
\]
Suppose $1-|a|^2<(1-\rho^2)\rho^{2\ell}$. Then the right side is less than
$|a|\rho^\ell=|az^\ell|$: with $t=1-|a|^2$ this reads
$t\bigl((1-\rho^2)^{-1}-\rho^{2\ell}\bigr)<(1-t)\rho^{2\ell}$, that is,
$t<(1-\rho^2)\rho^{2\ell}$. So by Rouch\'e's
theorem $b^m$ has exactly $\ell$ zeros in $|z|<\rho$, counted with
multiplicity. Since $m$ does not divide $\ell$, this is impossible. Hence
$1-|a|^2\ge(1-\rho^2)\rho^{2\ell}$ for every $\rho\in(0,1)$. The right side is
largest at $\rho^2=\ell/(\ell+1)$, where it equals
$\ell^\ell/(\ell+1)^{\ell+1}$.
\end{proof}

\begin{theorem}\label{thm:order}
Let $p\in(0,1)$, $f\in\M(p)$, $d\ge1$, let $h$ be a Schwarz function with a zero
of order at least $d$ at $0$, and let $e$ be holomorphic in $\D$ with
$|e|\le1$. For $n<d$ the coefficient $[z^n]\,e\,f(h)$ is $0$. For $n\ge d$,
with $m=\lfloor n/d\rfloor$, $\ell=n-md$, and $R$ and $q_m$ as in
Lemma~\ref{lem:slit}:
\begin{enumerate}
\item[(a)] $\bigl|[z^n]\,e\,f(h)\bigr|\le A_m(p)-R\,q_m\bigl(1-\bigl|[z^n]\,e\,h^m\bigr|\bigr)\le A_m(p)$.
\item[(b)] The bound $A_m(p)$ is attained, by $f=f_p$, $h(z)=z^d$ and $e(z)=z^\ell$.
\item[(c)] Let $e=1$. If $m$ divides $n$, then $|[z^n]f(h)|=A_m(p)$ holds if
and only if $h(z)=\lambda z^{n/m}$ with $|\lambda|=1$ and, when $m\ge2$,
$f=f_p$. If $m$ does not divide $n$, then
\[
\bigl|[z^n]f(h)\bigr|\le A_m(p)-R\,q_m\,(1-C_\ell)\le A_m(p)-\frac{2(1-R)}{R}\,(1-C_\ell),
\]
with $C_\ell<1$ from Lemma~\ref{lem:power-coef}; so $|[z^n]f(h)|$ stays below
$A_m(p)$ by at least an amount that depends only on $p$ and $\ell$.
\end{enumerate}
\end{theorem}

\begin{proof}
For $n<d$ we have $m=0$, and $[w^0]\,Ef=E(0)f(0)=0$ by
Lemma~\ref{lem:transfer-d}. Let $n\ge d$, so $m\ge1$. By
Lemma~\ref{lem:transfer-d} with $g=f$, $[z^n]\,e\,f(h)=[w^m]\,Ef$ for some
$|E|\le1$ with $E(0)=[z^n]\,e\,h^m$, and Proposition~\ref{prop:core} with $m$
in place of $n$ gives (a). For (b), $z^\ell f_p(z^d)$ has coefficient
$[w^m]\,f_p=A_m(p)$ at $z^{\ell+md}=z^n$.

For (c) let $e=1$. Equality in (a) forces $|[z^n]\,h^m|=1$, since $q_m>0$.
As $|h^m|\le1$, Parseval's identity then forces $h^m=\gamma z^n$ with
$|\gamma|=1$. So $m$ divides $n$, $h(z)/z^{n/m}$ is holomorphic with constant
modulus $1$, and $h(z)=\lambda z^{n/m}$ with $|\lambda|=1$. Then
$[z^n]f(h)=\lambda^m a_m$, where $a_m=[z^m]f$. For $m=1$ this has modulus
$1=A_1(p)$ for every $f$. For $m\ge2$, $|a_m|=A_m(p)$ holds only for $f=f_p$,
by Theorem~\ref{thm:main} with $h(z)=z$. Conversely these pairs attain
$A_m(p)$. If $m$ does not divide $n$, then $m\ge2$, $\ell\ge1$ and $m$ does not
divide $\ell$ (because $n=md+\ell$). Writing $h=z^db$ we get
$[z^n]\,h^m=[z^\ell]\,b^m$, which has modulus at most $C_\ell$ by
Lemma~\ref{lem:power-coef}. Now (a) and Lemma~\ref{lem:q-increasing} give
the bound.
\end{proof}

Parts (b) and (c) show that the weight $e$ matters once $d\ge2$. For $d=2$
and $n=5$, for example, $m=2$ does not divide $5$; for $f=f_p$, $e(z)=z$ and $h(z)=z^2$
the coefficient equals $A_2(p)=p+1/p$, while for $e=1$ it is at most
$A_2(p)-R\,q_2(1-\sqrt3/2)$, by (c). The exact maximum for $e=1$ in this case is the
following.

\begin{proposition}\label{prop:fifth}
Let $p\in(0,1)$, $B=p+1/p$, and let $x_*$ be the unique root in
$(1/\sqrt3,1/\sqrt2)$ of
\[
B\,(1-3x^2)+x\,(1-2x^2)=0 .
\]
For $f\in\M(p)$ and a Schwarz function $h$ with $h(0)=h'(0)=0$,
\[
\bigl|[z^5]\,f(h)\bigr|\le \Psi_*:=(1-x_*^2)(x_*^2+2Bx_*).
\]
Equality holds if and only if $f=f_p$ and $h(z)=h_*(vz)$ with $|v|=1$, where
$h_*(z)=z^2(x_*+z)/(1+x_*z)$. The values of $[z^5]\,f(h)$ over all such
$f$ and $h$ fill the closed disk of radius $\Psi_*$, and $\Psi_*<A_2(p)$.
\end{proposition}

We use a classical inequality of Carlson~\cite{Car} for bounded functions (see
also~\cite[Lemma~3.2]{LP}); we include a short proof of the case we need.

\begin{lemma}\label{lem:carlson}
If $b=\sum_{j\ge0}b_jz^j$ is holomorphic in $\D$ with $|b|\le1$, then
$|b_3|\le1-|b_0|^2-|b_1|^2$.
\end{lemma}

\begin{proof}
Let $s=(|b_0|^2+|b_1|^2)^{1/2}$; by Parseval's identity $s\le1$. If $s=0$
the claim is Cauchy's estimate $|b_3|\le1$. Otherwise consider
multiplication by $b$ on the Hardy space $H^2$, an operator of norm at most
$1$. Take the orthonormal pair $\{1,\ (\overline{b_1}z^2+\overline{b_0}z^3)/s\}$ of
inputs and the orthonormal pair $\{(b_0+b_1z)/s,\ z^3\}$ of outputs. The
$2\times2$ matrix of inner products $\langle b\,u_j,v_i\rangle$ between these inputs
$u_j$ and outputs $v_i$ (the compression of multiplication by $b$ to these pairs) is
$T=\begin{pmatrix}s&0\\ b_3&s\end{pmatrix}$, again of norm at most $1$. So
$I-T^*T\ge0$, and its determinant $(1-s^2)^2-|b_3|^2$ is nonnegative.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:fifth}]
Write $h=z^2b$ with $|b|\le1$, $b=\sum b_jz^j$, and $a_2=[z^2]f$. Only $h$ and
$h^2=z^4b^2$ reach $z^5$, so
\[
[z^5]\,f(h)=b_3+2a_2b_0b_1 .
\]
Put $x=|b_0|$ and $y=|b_1|$. By the Schwarz--Pick lemma $y\le1-x^2$; by
Lemma~\ref{lem:carlson} $|b_3|\le1-x^2-y^2$; and $|a_2|\le A_2(p)=B$ by~\eqref{eq:An}.
Hence $|[z^5]f(h)|\le1+Q(x,y)$ with $Q=2Bxy-x^2-y^2$, on the region
$0\le x\le1$, $0\le y\le1-x^2$.

If $Q(x,y)\le0$ the bound is at most $1$. If $Q(x,y)>0$, then $Q(tx,ty)=t^2Q(x,y)$
increases with $t\ge1$, and the ray $t\mapsto(tx,ty)$ meets the curve
$y=1-x^2$ at some $t\ge1$ inside the region. So it suffices to bound $1+Q$ on
that curve, where
\[
1+Q=(1-x^2)(x^2+2Bx)=:\Psi(x).
\]
Since $\Psi(1/2)=3/16+3B/4>1$, the maximum of the bound is $\max_{[0,1]}\Psi$. One
computes $\Psi'(x)/2=B(1-3x^2)+x(1-2x^2)$. This is positive for $x\le1/\sqrt3$
and negative for $x\ge1/\sqrt2$, and on the interval between, the derivative of $\Psi'(x)/2$,
which is $1-6Bx-6x^2$, is negative. So $\Psi$ has the unique maximum point $x_*$, and
$|[z^5]f(h)|\le \Psi(x_*)=\Psi_*$.

For $b(z)=(x+z)/(1+xz)$ one has $b_0=x$, $b_1=1-x^2$, $b_3=x^2(1-x^2)$, so both
inequalities above are equalities; and $f_p$ has $a_2=B$. Hence $f=f_p$,
$h=h_*$ give $[z^5]\,f(h)=\Psi(x_*)=\Psi_*$. Replacing $h_*(z)$ by $h_*(vz)$, which is
again a Schwarz function with a zero of order at least $2$ at $0$ for every
$|v|\le1$, multiplies the
coefficient by $v^5$; so the values fill the closed disk of radius $\Psi_*$.

Conversely, suppose equality holds. Then $Q(x,y)>0$, so $x,y>0$, and the
argument above forces $y=1-x^2$ and $x=x_*$. Equality in $2|a_2|xy\le2Bxy$
forces $|a_2|=B=A_2(p)$, so $f=f_p$ by Theorem~\ref{thm:main}, and $a_2=B>0$.
Equality $|b_1|=1-|b_0|^2$ in the Schwarz--Pick lemma forces $b$ to be a disk
automorphism, $b(z)=\lambda(x_*+\mu z)/(1+x_*\mu z)$ with $|\lambda|=|\mu|=1$.
Then $b_3=\lambda\mu^3x_*^2(1-x_*^2)$ and $b_0b_1=\lambda^2\mu x_*(1-x_*^2)$, and
the two terms of $b_3+2Bb_0b_1$ have the same argument only if
$\lambda\mu^3=\lambda^2\mu$, that is, $\lambda=\mu^2$. Then
$h(z)=z^2b(z)=h_*(\mu z)$.

Finally, $\Psi(x)=x^2(1-x^2)+2Bx(1-x^2)$ with $x^2(1-x^2)\le\frac14$ and
$2x(1-x^2)\le4/(3\sqrt3)<0.77$ on $[0,1]$. So $\Psi_*<\frac14+0.77B<B=A_2(p)$,
because $B>2$.
\end{proof}

\section{A question of Szapiel}\label{sec:szapiel}

Szapiel asked the following question~\cite[pp.~174--175, Problem~2]{Sza}. Let $F(z)=\sum_{j\ge1}a_j(F)z^j$ be in $\Sc$, and let
$c_1,\dots,c_n$ be complex numbers with
\begin{equation}\label{eq:sz13}
\Bigl|\sum_{j=1}^nc_j\zeta^{j-1}\Bigr|\le1\qquad\text{for all }|\zeta|\le1 .
\end{equation}
Does it follow that $\bigl|\sum_{j=1}^nc_ja_j(F)\bigr|\le n$ for every $F\in\Sc$?
He observes that the answer is yes for starlike $F$, and for the closed convex
hull of the starlike functions. The answer is yes for all of $\Sc$, and it
follows from Lemma~\ref{lem:product}. A stronger inequality, which already answers
the question, was in print before it was asked. Gruenberg, R{\o}nning and Ruscheweyh~\cite[Lemma~5.2]{GRR}
state that $\|F*W\|_\infty\le n\|W\|_\infty$ for $F\in\Sc$ and every polynomial $W$ of degree at
most $n$, where $*$ is the coefficientwise product; they credit it to
Sheil-Small~\cite{SS} and to de Branges~\cite{dB}. The choice $W(z)=z\sum_jc_jz^{j-1}$
gives Szapiel's inequality at $z=1$. We record the equality cases and the
counterpart for $\M(p)$.

\begin{proposition}\label{prop:szapiel}
Let $c_1,\dots,c_n$ satisfy~\eqref{eq:sz13}, $n\ge1$.
\begin{enumerate}
\item[(a)] For every $F\in\Sc$, $\bigl|\sum_{j=1}^nc_ja_j(F)\bigr|\le n$. For
$n\ge2$, equality holds if and only if $c_j=0$ for $j<n$, $|c_n|=1$, and
$F(z)=z/(1-\eta z)^2$ with $|\eta|=1$.
\item[(b)] Let $p\in(0,1)$. For every $f\in\M(p)$ with $f=\sum_ja_jz^j$ near $0$,
$\bigl|\sum_{j=1}^nc_ja_j\bigr|\le A_n(p)$. For $n\ge2$, equality holds if and
only if $c_j=0$ for $j<n$, $|c_n|=1$, and $f=f_p$.
\end{enumerate}
\end{proposition}

\begin{proof}
Put $P(w)=\sum_{j=1}^nc_jw^{n-j}$. On the unit circle
$|P(w)|=\bigl|\sum_jc_j\overline w^{\,j-1}\bigr|\le1$, so $|P|\le1$ in $\D$, and
$\sum_jc_ja_j=[w^n]\,PF$ for every function $F=\sum_ja_jw^j$.

(a) The bound is Lemma~\ref{lem:product} with $E=P$. Suppose equality holds,
$n\ge2$. With $F=wM^2$ and $M_n$ as in the proof of Lemma~\ref{lem:product},
equality forces $\|PM_n\|_{H^2}=\|M_n\|_{H^2}$, that is,
$\int_\T(1-|P|^2)\,|M_n|^2\,d\sigma=0$. Since $M_n$ is a polynomial with
$M_n(0)=1$, it vanishes at only finitely many points, so $|P|=1$ on $\T$. A
polynomial of modulus $1$ on $\T$ is a unit multiple of a power of $w$: if its
lowest and highest powers $w^{i_1}$ and $w^{i_2}$ were different, $|P|^2$ would
have the nonzero Fourier coefficient $c\,\overline{c'}$ at index $i_2-i_1$, where $c$,
$c'$ are the two extreme coefficients. So $P=\gamma w^{n-k}$ for a single $k$, that is,
$c_k=\gamma$ with $|\gamma|=1$ and all other $c_j=0$. Then
$n=|a_k(F)|\le k\le n$ by de Branges' theorem~\cite{dB}, so $k=n$ and
$|a_n(F)|=n$, which holds only for $F(z)=z/(1-\eta z)^2$, $|\eta|=1$~\cite{dB}.
Conversely these choices give equality.

(b) By Proposition~\ref{prop:core} with $E=P$,
$\bigl|\sum_jc_ja_j\bigr|\le A_n(p)-R\,q_n(1-|c_n|)$, because $P(0)=c_n$.
Equality forces $|P(0)|=1$, so $P$ is the constant $c_n$ and $c_j=0$ for
$j<n$. Then $|a_n|=A_n(p)$, and $f=f_p$ by Theorem~\ref{thm:main} with
$h(z)=z$. Conversely these choices give equality.
\end{proof}

Part (b) also has a form for an inner map with a zero of higher order. Let
$d$, $h$, $n\ge d$ and $m=\lfloor n/d\rfloor$ be as in Section~\ref{sec:order}, let
$f\in\M(p)$, and let $W$ be a polynomial of degree at most $n$. Then the
coefficientwise product of $f\circ h$ (a power series near $0$) and $W$ is a
polynomial, and
\[
\|(f\circ h)*W\|_\infty\le A_m(p)\,\|W\|_\infty .
\]
Indeed, for $|\zeta|=1$ and $W\ne0$ the polynomial
$e(z)=z^nW(\zeta/z)/\|W\|_\infty$ satisfies $|e|\le1$ on $\T$, hence in $\D$, and
$[z^n]\,e\,(f\circ h)=((f\circ h)*W)(\zeta)/\|W\|_\infty$. Theorem~\ref{thm:order}(a),
which allows any weight $|e|\le1$, gives the bound. The choice $f=f_p$,
$h(w)=w^d$ and $W(w)=w^{md}$ attains it.

\section{Stability near the extremal functions}\label{sec:stability}

By Lemma~\ref{lem:transfer} and Proposition~\ref{prop:core}, $|[z^n]\,e\,f(h)|=A_n(p)$
for $n\ge2$ forces $|e(0)|=|h'(0)|=1$, so $e$ is a unimodular constant and $h$ a
rotation; then $f=f_p$ by Theorem~\ref{thm:main}. Here we show that a
coefficient close to $A_n(p)$ forces each of the three functions to be close
to its extremal form, with explicit constants. Throughout, $p\in(0,1)$,
$B=p+1/p$, $R=4/(B+2)$, and $q$, $\chi=q^{-1}$ are as in Lemma~\ref{lem:slit}
and Proposition~\ref{prop:core}. For $f\in\M(p)$ we write $a_2=[z^2]f$; by~\eqref{eq:An},
$|a_2|\le B$, so $B-\Real a_2\ge0$, and $B-\Real a_2=0$ only for $f=f_p$
(Theorem~\ref{thm:main} with $n=2$ and $h(z)=z$).

\begin{theorem}\label{thm:deficit}
Let $f\in\M(p)$, $n\ge2$, and put $\kappa_1=[z^n]q$ and $\kappa_2=[z^n]q^2$, both
positive by Lemma~\ref{lem:slit}. For every holomorphic $E$ in $\D$ with $|E|\le1$,
\[
\bigl|[z^n]\,Ef\bigr|\le A_n(p)-R^2\,\frac{\kappa_1\kappa_2}{\kappa_1+4\kappa_2}\,
\bigl(B-\Real a_2\bigr).
\]
By Lemma~\ref{lem:transfer}, the same bound holds for $[z^n]\,e\,f(h)$, for every
Schwarz function $h$ and every holomorphic $e$ with $|e|\le1$.
\end{theorem}

\begin{proof}
Let $F=(f\circ\chi)/R\in\Sc$ as in the proof of Proposition~\ref{prop:core},
and $\alpha=[w^2]F$. From $J(\chi(w))+2=(J(w)+2)/R$ (identity~\eqref{eq:slit}
at $z=\chi(w)$), comparing the constant terms of the Laurent expansions at $0$
gives $\chi(w)=Rw-2R(1-R)w^2+O(w^3)$. Hence $\alpha=Ra_2-2(1-R)$, and since
$4-2R=RB$,
\[
2-\Real\alpha=R\,\bigl(B-\Real a_2\bigr).
\]
Let $\Phi=F\cdot(E\circ\chi)=\sum_kd_kw^k$, so $Ef=R\,\Phi\circ q$. Here
$d_1=E(0)$, $d_2=\alpha E(0)+RE'(0)$, and $|d_k|\le k$ by
Lemma~\ref{lem:product}. With $S_k=[z^n]q^k\ge0$, as in the proof of
Proposition~\ref{prop:core},
\[
\frac{A_n(p)-|[z^n]\,Ef|}{R}\ \ge\ \kappa_1+2\kappa_2-\bigl|d_1\kappa_1+d_2\kappa_2\bigr|,
\]
because $A_n(p)=R\sum_kkS_k$, $S_k\ge0$ and $|d_k|\le k$, so the terms with $k\ge3$
contribute at least $0$ to the difference. Put $\rho=|E(0)|$
and $K=\kappa_1+2\kappa_2$. By the Schwarz--Pick lemma $|E'(0)|\le1-\rho^2$, so
\[
\bigl|d_1\kappa_1+d_2\kappa_2\bigr|\le \rho\,|\kappa_1+\alpha\kappa_2|+R\kappa_2(1-\rho^2).
\]
Bieberbach's inequality $|\alpha|\le2$~\cite{Bie} and the identity
$K^2-|\kappa_1+\alpha\kappa_2|^2=2\kappa_1\kappa_2(2-\Real\alpha)+\kappa_2^2(4-|\alpha|^2)$
give $K-|\kappa_1+\alpha\kappa_2|\ge\kappa_1\kappa_2(2-\Real\alpha)/K$. Hence
\[
\frac{A_n(p)-|[z^n]\,Ef|}{R}\ \ge\ \rho\,\frac{\kappa_1\kappa_2}{K}\,(2-\Real\alpha)
+(1-\rho)\bigl\{\kappa_1+\bigl(2-R(1+\rho)\bigr)\kappa_2\bigr\}.
\]
The factor multiplying $\rho$ and the factor multiplying $1-\rho$ both dominate
$\kappa_1\kappa_2(2-\Real\alpha)/(\kappa_1+4\kappa_2)$: the first because
$K\le\kappa_1+4\kappa_2$; the second because $2-\Real\alpha\le4$,
$4\kappa_2/(\kappa_1+4\kappa_2)\le1$ and $R(1+\rho)\le2R<2$. So the right side is at
least $\kappa_1\kappa_2(2-\Real\alpha)/(\kappa_1+4\kappa_2)$, and the identity for
$2-\Real\alpha$ gives the claim.
\end{proof}

The second-coefficient deficit $B-\Real a_2$ controls the distance of $f$ from
$f_p$. We use the chordal distance
$d_{\rm ch}(x,y)=|x-y|/\bigl((1+|x|^2)(1+|y|^2)\bigr)^{1/2}$ on the sphere, and the
norm of the Hardy space $H^1$ for the normalized arc measure $\sigma$.

\begin{theorem}\label{thm:outer}
Let $f\in\M(p)$. The function $\Delta=1/f-1/f_p$ is holomorphic in $\D$, and
\[
\bigl\|(1-z)\,\Delta(z)\bigr\|_{H^1}\le\frac{4\sqrt2}{R}\,\bigl(B-\Real a_2\bigr)^{1/2}.
\]
Consequently, for $0<r<1$,
\[
\sup_{|z|\le r}d_{\rm ch}\bigl(f(z),f_p(z)\bigr)\le\frac{4\sqrt2}{R\,(1-r)^2}\,
\bigl(B-\Real a_2\bigr)^{1/2}.
\]
The exponent $1/2$ cannot be replaced by a larger number.
\end{theorem}

\begin{proof}
Since $f$ is one-to-one with $f(0)=0$, $1/f$ is holomorphic in $\D\setminus\{0\}$,
with the principal part $1/z$ at $0$; the same holds for $1/f_p$. So $\Delta$ is
holomorphic in $\D$. It lies in $H^2$: the function $\zeta\mapsto1/f(1/\zeta)
=\zeta-a_2+\sum_{k\ge1}c_k\zeta^{-k}$ is one-to-one in $|\zeta|>1$, so
$\sum_kk|c_k|^2\le1$ by the area theorem~\cite{Dur}, and
$1/f-1/z=-a_2+\sum_kc_kz^k$; the same holds for $f_p$.

\emph{Step 1: the slit disk.} Let $F=(f\circ\chi)/R\in\Sc$ and $\alpha=[w^2]F$ as
in the proof of Theorem~\ref{thm:deficit}. Let $N=(w/F)^{1/2}$ with $N(0)=1$,
$N=\sum_{j\ge0}\nu_jw^j$, so $\nu_1=-\alpha/2$. The odd function $z/N(z^2)$ is
the function $F_2$ of Lemma~\ref{lem:product}, so it lies in $\Sc$, and
$\zeta\mapsto\zeta N(\zeta^{-2})=\zeta+\sum_{j\ge1}\nu_j\zeta^{1-2j}$ is one-to-one in
$|\zeta|>1$. The area theorem gives $\sum_{j\ge1}(2j-1)|\nu_j|^2\le1$. Hence
\[
\bigl\|N-(1-w)\bigr\|_{H^2}^2=1+2\Real\nu_1+\sum_{j\ge1}|\nu_j|^2\le2-\Real\alpha
=R\,\bigl(B-\Real a_2\bigr),
\]
and $\|N\|_{H^2}^2\le2$. By~\eqref{eq:majorant}, $f_p(\chi(w))=Rw/(1-w)^2$,
while $f(\chi(w))=RF(w)=Rw/N(w)^2$. Therefore
\[
R\,\Delta(\chi(w))=\frac{N(w)-(1-w)}{w}\,\bigl(N(w)+1-w\bigr),
\]
where the first factor is holomorphic because $N(0)=1$. By the Cauchy--Schwarz
inequality on $\T$,
$R\,\|\Delta\circ\chi\|_{H^1}\le\bigl(R(B-\Real a_2)\bigr)^{1/2}\cdot2\sqrt2$.

\emph{Step 2: back to the disk.} We show
\begin{equation}\label{eq:back}
\|(1-z)\,g\|_{H^1}\le\frac2{\sqrt R}\,\|g\circ\chi\|_{H^1}
\end{equation}
for every $g\in H^2$. Since $q$ has real coefficients, $q(\bar z)=\overline{q(z)}$.
It maps the segment $(-1,p)$ onto $(-1,1)$ and, because $q'(0)>0$, the upper
half of $\D\setminus[p,1)$ onto the upper half-disk. The map $q$ extends
continuously to the arc $\{e^{it}:0<t<\pi\}$, with values on the upper half of
$\T$. For $|z|=1$ we have $J(z)+2=4\cos^2(t/2)$ when $z=e^{it}$, so~\eqref{eq:slit} gives
$q(e^{it})=e^{i\theta(t)}$ with
\[
\cos\frac{\theta(t)}2=\sqrt R\,\cos\frac t2,\qquad 0<t<\pi .
\]
So $\theta$ increases from $\theta_0=2\arccos\sqrt R$ to $\pi$, and
\[
\theta'(t)=\frac{\sqrt R\sin(t/2)}{\sin(\theta(t)/2)}\ge\sqrt R\sin\frac t2
=\frac{\sqrt R}2\,\bigl|1-e^{it}\bigr| .
\]
The lower arc is symmetric. For a polynomial $g$, the change of variables
$\theta=\theta(t)$ on these two arcs, and dropping the arc $|\theta|<\theta_0$, which is the image of the slit, give
$\|g\circ\chi\|_{H^1}\ge(\sqrt R/2)\|(1-z)g\|_{H^1}$, which is~\eqref{eq:back}.
For $g\in H^2$ let $g_j$ be its Taylor sections. Then $(1-z)g_j\to(1-z)g$ in
$H^2$, and $g_j\circ\chi\to g\circ\chi$ in $H^2$ by Littlewood's
subordination theorem~\cite{DurHp}, since $\chi(0)=0$. So~\eqref{eq:back}
holds for $g$.

Steps 1 and 2 with $g=\Delta$ give the $H^1$ bound. For $|z|\le r$, Cauchy's
formula gives $|g(z)|\le\|g\|_{H^1}/(1-|z|)$ for $g\in H^1$; with $g=(1-z)\Delta$ and
$|1-z|\ge1-r$ we get $|\Delta(z)|\le\|(1-z)\Delta\|_{H^1}/(1-r)^2$. Finally,
$d_{\rm ch}$ is invariant under $x\mapsto1/x$ and at most the Euclidean
distance, so $d_{\rm ch}(f(z),f_p(z))\le|\Delta(z)|$ for $z\ne0$, and both maps
vanish at $z=0$.

For the exponent, let $\eta=e^{i\lambda}$ and
$f_\lambda(z)=z/\bigl((1-z/p)(1-\eta pz)\bigr)$. It is in $\M(p)$: its other
pole $1/(\eta p)$ lies outside $\D$, and $f_\lambda(z)=f_\lambda(w)$ means
$(z-w)(1-\eta zw)=0$. Here $B-\Real a_2=p(1-\cos\lambda)$, of order
$\lambda^2$, while $1/f_\lambda-1/f_p=(1-\eta)(p-z)$ has size of order
$|\lambda|$ at every fixed $z\ne p$ in $\D$; on a fixed disk the chordal
distance between $f_\lambda$ and $f_p$ is therefore at least a positive constant
times $|\lambda|$.
\end{proof}

Theorems~\ref{thm:deficit} and~\ref{thm:outer} together say: if
$|[z^n]\,e\,f(h)|\ge A_n(p)-\varepsilon$ for some $n\ge2$, then
$B-\Real a_2\le\varepsilon\,(\kappa_1+4\kappa_2)/(R^2\kappa_1\kappa_2)$, and $f$ is within
$C\varepsilon^{1/2}$ of $f_p$ in the chordal metric on $|z|\le r$, where $C$ depends on $n$,
$p$ and $r$. The same
family $f_\lambda$, with $e=1$ and $h(z)=z$, shows that $\varepsilon^{1/2}$ is the
right order: $A_n(p)-|[z^n]f_\lambda|\le\sum_{j<n}p^{2j+1-n}(1-\cos j\lambda)$
is of order $\lambda^2$. For the weight and the inner map the dependence is
linear.

\begin{proposition}\label{prop:weight-inner}
Let $f\in\M(p)$, $h$ a Schwarz function, $e$ holomorphic in $\D$ with $|e|\le1$,
$n\ge1$, and $\varepsilon=A_n(p)-|[z^n]\,e\,f(h)|$. There are constants $u$, $v$ of
modulus $1$ such that for $0<r<1$
\[
\sup_{|z|\le r}|e(z)-u|\le\frac{1+r}{1-r}\,\frac{\varepsilon}{R\,q_n},\qquad
\sup_{|z|\le r}|h(z)-vz|\le r\,\frac{1+r}{1-r}\,\frac{\varepsilon}{R\,q_n}.
\]
The linear dependence on $\varepsilon$ cannot be improved.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:transfer} and Proposition~\ref{prop:core},
$\varepsilon\ge R\,q_n\bigl(1-|e(0)|\,|h'(0)|^n\bigr)$, and since $|e(0)|,|h'(0)|\le1$
both $1-|e(0)|$ and $1-|h'(0)|$ are at most $1-|e(0)|\,|h'(0)|^n\le\varepsilon/(Rq_n)$.
Let $b$ be holomorphic in $\D$ with $|b|\le1$, $b_0=b(0)$, and let $\xi=b_0/|b_0|$
(any unimodular number if $b_0=0$). For $|z|\le r$ the
Schwarz--Pick lemma gives $|b(z)-b_0|\le r(1-|b_0|^2)/(1-r|b_0|)$, hence
\[
|b(z)-\xi|\le(1-|b_0|)\Bigl(\frac{r(1+|b_0|)}{1-r|b_0|}+1\Bigr)\le(1-|b_0|)\,\frac{1+r}{1-r}.
\]
Apply this to $b=e$ and to $b=h(z)/z$, for which $b_0=h'(0)$.

For $f=f_p$, the weight $e=1-t$ gives $\varepsilon=tA_n(p)$, and its distance
from every unimodular constant is at least $t$. The inner map $h(z)=(1-t)z$
gives $\varepsilon=(1-(1-t)^n)A_n(p)\le ntA_n(p)$, and on $|z|=r$ its distance
from every rotation is at least $rt$.
\end{proof}

\section{A sharp derivative bound for an arbitrary source domain}\label{sec:source}

Theorem~\ref{thm:deriv} treats the disk and convex domains by two different
arguments. One number $\tau(\Omega,z_0)$, attached to the source and the base
point, covers both cases, and the bound in terms of $\tau$ is sharp for every
value of $\tau$. Let $\Omega\subset\Ch$ be a simply connected domain
whose complement has at least two points, $z_0\in\Omega\cap\C$, and let
$\phi:\D\to\Omega$ be the conformal map with $\phi(0)=z_0$ and
$\phi'(0)=R_s>0$. Put
\[
s=\frac{\phi-z_0}{R_s},\qquad V(w)=\frac1{s(w)}-\frac1w,\qquad
\tau =\tau (\Omega,z_0)=\sup_{w\in\D}|V(w)| .
\]
Since $s(w)=w+O(w^2)$, the function $V$ is holomorphic in $\D$ (at a pole of $s$,
$1/s$ vanishes). It is bounded: a closed disk $|x|\le\delta$ lies in $s(\D)$ and
its preimage under $s$ is a compact subset of $\D$ that contains a disk around
$0$. Outside the preimage $|1/s|<1/\delta$ and $|1/w|$ is bounded, and on the
preimage $V$ is continuous. So $0\le \tau <\infty$. For $\Omega=\D$, the map
$\phi(w)=(z_0+w)/(1+\overline{z_0}w)$ gives $s(w)=w/(1+\overline{z_0}w)$, so
$V\equiv\overline{z_0}$ and $\tau (\D,z_0)=|z_0|$. If $\Omega\ne\C$ is convex, the
proof of Theorem~\ref{thm:deriv}(b) shows $w/s(w)=1+wv(w)$ with $|v|\le1$, that is,
$V=v$ and $\tau \le1$. If $\infty\in\Omega$, then $V(w_1)=-1/w_1$ at the pole $w_1$ of $s$,
so $\tau >1$. We extend~\eqref{eq:Dn} to all $\tau \ge0$ by
\[
D_n(p,\tau )=\sum_{k=1}^n\binom{n-1}{k-1}\tau ^{\,n-k}A_k(p),
\]
which for $n\ge2$ increases strictly with $\tau $.

\begin{theorem}\label{thm:source}
Let $\Omega$, $z_0$, $R_s$ and $\tau =\tau (\Omega,z_0)$ be as above, let
$\Pi\subset\Ch$ be a simply connected domain whose complement has at least two
points, and let $G:\Omega\to\Pi$ be a meromorphic map (holomorphic as a map into the sphere), with
$w_0=G(z_0)$ finite. With $R_t=R(w_0,\Pi)$ and $p$ as in
Theorem~\ref{thm:deriv}, for every $n\ge1$
\[
\frac{R_s^n\,|G^{(n)}(z_0)|}{n!\,R_t}\le D_n(p,\tau ).
\]
For every $p\in(0,1]$ and every $\tau\ge0$ there are $\Omega$, $z_0$, $\Pi$ and $G$ with
these values for which equality holds.
\end{theorem}

Since $\tau (\D,z_0)=|z_0|$, $\tau \le1$ for convex $\Omega$, and $D_n$ increases with
$\tau $, Theorem~\ref{thm:source} contains both parts of Theorem~\ref{thm:deriv}.
It also covers sources that contain $\infty$, for which $\tau >1$.

\begin{proof}
Let $H=(G\circ\phi-w_0)/R_t$. Lemma~\ref{lem:centered} and its proof hold
without change for $\Omega\subset\Ch$, so $|[w^k]\,EH|\le A_k(p)$ for every
$k\ge1$ and every holomorphic $E$ with $|E|\le1$. The Fej\'er step in the
proof of Theorem~\ref{thm:deriv}(b) then gives
\begin{equation}\label{eq:Hprime}
\bigl|[w^{k-1}]\,H'E\bigr|\le k\,A_k(p)\qquad(k\ge1,\ |E|\le1).
\end{equation}
Near $x=0$ we have $G(z_0+R_sx)=w_0+R_t\,H(s^{-1}(x))$, and
$w/s(w)=1+wV(w)$. If $\tau =0$, then $s(w)=w$ and the claim is
$|[w^n]H|\le A_n(p)$. If $\tau >0$, the Lagrange inversion formula and the
binomial theorem give
\[
\frac{R_s^nG^{(n)}(z_0)}{n!\,R_t}=[x^n]\,H(s^{-1}(x))
=\frac1n\,[w^{n-1}]\,H'(w)\bigl(1+wV(w)\bigr)^n
=\sum_{j=0}^{n-1}\frac1n\binom nj\,\tau ^j\,[w^{n-1-j}]\,H'\Bigl(\frac V\tau\Bigr)^{j}.
\]
Apply~\eqref{eq:Hprime} with $E=(V/\tau )^j$ and $k=n-j$, and use
$\frac kn\binom nj=\binom{n-1}{k-1}$.

For sharpness let $s(w)=w/(1+\tau w)$, which maps $\D$ onto a disk if $\tau <1$, a
half-plane if $\tau =1$, and the exterior of a closed disk, with $\infty$, if
$\tau >1$. Here $V\equiv \tau $. Take $\Omega=s(\D)$, $z_0=0$, $\phi=s$ (so $R_s=1$),
$\Pi=f_p(\D)$ and $G=f_p\circ s^{-1}$ (for $p=1$, $f_1(z)=z/(1-z)^2$ is the Koebe
function). Then $R_t=1$ and the target parameter is $p$. Since $s^{-1}(x)=x/(1-\tau x)$,
\[
[x^n]\,f_p\Bigl(\frac x{1-\tau x}\Bigr)=\sum_{k=1}^nA_k(p)\,[x^n]\frac{x^k}{(1-\tau x)^k}
=\sum_{k=1}^n\binom{n-1}{k-1}\tau ^{\,n-k}A_k(p)=D_n(p,\tau ). \qedhere
\]
\end{proof}

For $0<p<1$ the equality cases are the following.

\begin{theorem}\label{thm:source-eq}
In Theorem~\ref{thm:source} let $0<p<1$, $n\ge2$ and $\tau >0$. Equality holds if
and only if there are $\eta,\beta$ of modulus $1$ with
\[
s(w)=\frac w{1+\tau\eta w}\qquad\text{and}\qquad
\frac{G(\phi(w))-w_0}{R_t}=\beta f_p(\eta w).
\]
\end{theorem}

\begin{proof}
In the last display of the proof of Theorem~\ref{thm:source}, the term with
index $j$ has modulus at most $\binom{n-1}{k-1}\tau ^{\,n-k}A_k(p)$, $k=n-j$. Equality
forces equality in every term. The term $j=0$ is $[w^n]H$, so $|[w^n]H|=A_n(p)$.
In the proof of Lemma~\ref{lem:centered}, $H=(a/R_t)\,f\circ h$ with $|a|=R_t$,
so Theorem~\ref{thm:main} gives $f=f_p$ and a rotation $h$; that is,
$H(w)=\beta f_p(uw)$ with $|\beta|=|u|=1$. The term $j=n-1$ is
$H'(0)V(0)^{n-1}=\beta u\,V(0)^{n-1}$, so $|V(0)|=\tau =\sup|V|$, and by the maximum
principle $V\equiv \tau \eta$ with $|\eta|=1$; that is, $s(w)=w/(1+\tau\eta w)$. Then
\[
[x^n]\,H(s^{-1}(x))=\beta\sum_{k=1}^n\binom{n-1}{k-1}\tau ^{\,n-k}A_k(p)\,u^k\eta^{\,n-k},
\]
and all coefficients are positive. The terms $k=1$ and $k=2$ have the same
argument only if $u=\eta$, and then all terms have the same argument. This
proves both directions.
\end{proof}

\begin{corollary}\label{cor:deriv-eq}
Let $0<p<1$ and $n\ge2$ in Theorem~\ref{thm:deriv}.
\begin{enumerate}
\item[(a)] For $\Omega=\D$, equality holds if and only if
$G(z)=w_0+R_t\,\beta f_p\bigl(\eta\,\phi^{-1}(z)\bigr)$ with
$\phi(w)=(z_0+w)/(1+\overline{z_0}w)$, $|\beta|=1$, and $\eta=\overline{z_0}/|z_0|$ if
$z_0\ne0$, any $|\eta|=1$ if $z_0=0$.
\item[(b)] For convex $\Omega\ne\C$, equality holds if and only if $\Omega$ is a
half-plane and $G(z)=w_0+R_t\,\beta f_p\bigl(\eta\,\phi^{-1}(z)\bigr)$ with
$\phi(w)=z_0+R_s\,w/(1+\eta w)$ and $|\beta|=|\eta|=1$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Here $V\equiv\overline{z_0}$ and $\tau =|z_0|$. For $z_0\ne0$ apply
Theorem~\ref{thm:source-eq}; its condition on $s$ holds with
$\eta=\overline{z_0}/|z_0|$. For $z_0=0$, $D_n(p,0)=A_n(p)$, and equality means
$|[w^n]H|=A_n(p)$, that is, $H(w)=\beta f_p(\eta w)$ as in the previous proof.
(b) Here $\tau \le1$, and since $D_n(p,\tau )$ increases strictly with $\tau $, equality
with $D_n(p,1)$ forces $\tau =1$. Theorem~\ref{thm:source-eq} gives
$s(w)=w/(1+\eta w)$, which maps $\D$ onto the half-plane
$\{x:\Real(\eta x)<1/2\}$, and the form of $G$.
\end{proof}

\section{Discussion}\label{sec:discussion}
Theorem~\ref{thm:main} settles the generalized Goodman conjecture for every $n$
and every $p$, in a stronger weighted form; Figure~\ref{fig:before} shows what
was known before. For $e=1$ and $n\ge2$ only $f=f_p$ with a rotation $h$ attains
the bound, and Theorem~\ref{thm:deriv} resolves both derivative conjectures of
2008.
Section~\ref{sec:szapiel} also corrects the record on one point: the question
that Szapiel asked in 1994~\cite[pp.~174--175, Problem~2]{Sza} was already
answered by an inequality of Gruenberg, R{\o}nning and Ruscheweyh from
1990~\cite{GRR}.

Several natural questions lie just beyond these theorems. If the inner map $h$
has a zero of order at least $d$ at the origin and $n\ge d$, then
$|[z^n](f\circ h)|\le A_m(p)$ with $m=\lfloor n/d\rfloor$, and equality occurs
precisely when $m$ divides $n$, for example for $f_p$ and
$h(z)=z^{n/m}$~\Further{Theorem~12}; for $d=2$ and $n=5$ we determine the exact
maximum~\Further{Proposition~13}. Finding the sharp bound when $m$ does not
divide $n$ remains open, beginning with $d=2$ and $n=7$.

One can also ask how rigid the extremal maps are. For $n\ge2$, if
$|[z^n](f\circ h)|\ge A_n(p)-\varepsilon$, then $f$ lies within
$C\varepsilon^{1/2}$ of $f_p$ in the chordal metric on the disk $|z|\le r$ for
any $r<1$, where $C$ depends only on $n$, $p$ and $r$, and the exponent $1/2$ is
sharp~\Further{Theorems~16 and~17}. The optimal constants $C$ are not known.

Finally, for meromorphic maps from an arbitrary simply connected source domain
$\Omega$ whose complement has at least two points, the bound of
Theorem~\ref{thm:deriv}(a) persists with $|z_0|$ replaced by
$\tau(\Omega,z_0)=\sup_{w\in\D}|R_s/(\phi(w)-z_0)-1/w|$, where $\phi$ maps $\D$
conformally onto $\Omega$ with $\phi(0)=z_0$ and $\phi'(0)=R_s>0$; this quantity
equals $|z_0|$ for the disk and is at most $1$ when $\Omega$ is
convex~\Further{Theorem~19}. For $n\ge2$ we characterize the extremal maps when
the target contains $\infty$~\Further{Theorem~20 and Corollary~21}, whereas the
extremal maps for a general source domain and a planar target remain to be
identified.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Google's Gemini, Anthropic's Claude and OpenAI's ChatGPT. The author takes full responsibility for the paper.

\end{document}